\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=29mm]{geometry}
\usepackage{microtype,enumitem,listings}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={On Artin L-functions with a cubic complement},pdfauthor={Hernandez Juan}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\A}{\mathbb A}
\newcommand{\F}{\mathbb F}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\Nm}{\operatorname{N}}
\DeclareMathOperator{\Rea}{Re}

\title{On Artin \(L\)-functions with a cubic complement}
\author{Hernandez Juan}
\date{November 26, 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove a real-zero criterion for the Artin conjecture for representations
whose projective image is a Frobenius group with abelian kernel and
complement of order three.
Nonvanishing of the Dedekind zeta function of the complement fixed field
on \((0,1)\) implies cuspidal automorphic matching outside finitely many
places and entire continuation of the original Artin \(L\)-function.
Unconditionally, the exceptional primes of a canonical cyclic descent
have summable reciprocal norms.
\end{abstract}

\section{The statement}

Let \(F\) be a number field, let \(G_F=\Gal(\overline F/F)\), and let
\(\rho:G_F\longrightarrow\GL(V)\) be a continuous representation with
finite image. We use the Artin and automorphic local normalizations in
which matching unramified parameters have identical Euler polynomials.
The Artin conjecture asserts that \(L_F(s,\rho)\) is entire when
\(\rho\) is irreducible and nontrivial \cite{Artin}. Throughout the paper,
an Artin \(L\)-function without a superscript contains \emph{all} finite
local factors. A completed function additionally contains its
archimedean factors and conductor power.

Here the projective image belongs to a classical class of Frobenius
groups. Write
\begin{equation}\label{eq:Q}
 Q=A\rtimes C,\qquad C=\langle c\rangle\simeq C_3,
 \qquad |A|=n^2,
\end{equation}
where \(A\) is finite abelian and
\begin{equation}\label{eq:free}
 \{a\in A:c(a)=a\}=\{0\}.
\end{equation}
We use additive notation for \(A\). Both nonidentity elements of \(C\)
act without a nonzero fixed point. In particular the nonzero elements
of \(A\) occur in orbits of size three, so
\begin{equation}\label{eq:coprime}
 n^2\equiv1\pmod3,\qquad 3\nmid n.
\end{equation}
The coprimality used below is therefore a consequence of the group
hypotheses, rather than an additional restriction.

\begin{theorem}\label{thm:main}
Let \(n>1\), and let \(\rho:G_F\to\GL_n(\C)\) be irreducible with finite
image. Suppose that its projective image is the group in
\eqref{eq:Q}--\eqref{eq:free}. Let \(K/F\) be the Galois extension cut out
by the projective kernel, and put
\[
 E=K^A,\qquad M=K^C.
\]
Thus \(E/F\) is cyclic cubic and \([M:F]=n^2\).
There is a unitary cuspidal automorphic representation \(\pi\) of
\(\GL_n(\A_F)\), uniquely determined among the descents of the
automorphic representation associated with \(\rho|_{G_E}\) by
\(\omega_\pi=\det\rho\), with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item Let \(S\) be a sufficiently large finite set of finite places,
and let \(\mathcal B\) be the places \(v\notin S\) at which the
unramified parameters of \(\pi_v\) and \(\rho\) differ. Then
\begin{equation}\label{eq:summability}
 \sum_{v\in\mathcal B}\frac1{\Nm v}<\infty.
\end{equation}
In particular \(\mathcal B\) has Dirichlet density zero.
\item If
\begin{equation}\label{eq:nonvanishing}
 \zeta_M(\sigma)\ne0\qquad\text{for every real }0<\sigma<1,
\end{equation}
then \(\mathcal B\) is finite. Both \(L_F(s,\rho)\) and its completed
function are entire.
\end{enumerate}
\end{theorem}

The conclusion in (ii) is about the original irreducible Artin
representation, not merely its adjoint. The hypothesis is explicitly
conditional. It is not deduced here from a general assertion about
Dedekind zeta functions. The generalized tetrahedral family of Lapid,
with \(A=(\F_q^2,+)\) and \(n=q\), is included
\cite[\S5]{Lapid}. The formulation above also permits abelian groups
\(A\) not supplied with a vector-space structure over a finite field.
It asserts a result about a given representation; it does not assert
the existence of a representation or a number-field realization for
every abstract semidirect product.

The cyclic descent comes from Arthur--Clozel and the determinant
normalization in Lapid \cite{AC,Lapid}. The analytic argument uses a
positive Euler quotient and Landau's theorem, in the manner of
Calegari's work on \(S_5\)-extensions \cite[Lemmas 15--17]{Calegari}.
We give the group-theoretic and local calculations in full, as well as
the argument at \(s=0\) and the passage from partial matching to the
complete Artin function. Section~\ref{sec:adjoint} records a separate
classical consequence for primitive solvable adjoints. Appendix~A
contains the complete source and output of a finite check; none of the
proofs depends on that check.

\section{The finite group and its endomorphisms}\label{sec:group}

Put \(G=\rho(G_F)\), regarded as a finite subgroup of \(\GL(V)\). Let
\(Z=G\cap\C^\times I\), and let \(N\) be the inverse image of \(A\) in
\(G\). Then \(G/Z=Q\), \(N/Z=A\), \(G/N=C\), and
\([N,N]\subset Z\). In particular \(N\) is nilpotent of class at most
two. Averaging a Hermitian form over \(G\) makes its action unitary.

\begin{lemma}\label{lem:restriction}
The restriction of \(V\) to \(N\) is irreducible.
\end{lemma}
\begin{proof}
Clifford theory writes \(V|_N\) as equal-multiplicity copies of the
distinct \(G\)-conjugates of an irreducible \(N\)-module \(W\). Its orbit
has size one or three. Size three would imply \(3\mid n\), contrary
to \eqref{eq:coprime}. Thus \(W\) is invariant under \(G\).

For completeness, invariance across this cyclic quotient implies
extension. Choose \(x\in G\) mapping to a generator of \(G/N\), and an
intertwiner \(T\) on \(W\) such that
\(T W(h)T^{-1}=W(xhx^{-1})\) for \(h\in N\).
The operator \(T^3W(x^3)^{-1}\) commutes with \(W(N)\), and hence is
scalar. Also \(T\) commutes with \(W(x^3)\). Multiplying \(T\) by a
suitable complex scalar gives \(T^3=W(x^3)\); this defines an extension
\(\widetilde W\) to \(G\). The multiplicity space
\(\operatorname{Hom}_N(\widetilde W,V)\) is then an irreducible ordinary
representation of \(G/N\). All irreducible representations of the
cyclic group \(G/N\) have dimension one. The multiplicity is therefore
one.
\end{proof}

The scalar action identifies each commutator with a complex root of
unity. Define
\begin{equation}\label{eq:b}
 b:A\times A\longrightarrow\C^\times,
 \qquad b(a,a')=[x_a,x_{a'}],
\end{equation}
where \(x_a,x_{a'}\) are lifts to \(N\), and
\([x,y]=xyx^{-1}y^{-1}\). Centrality of the commutators shows that
\(b\) is well defined, alternating, and multiplicative in each
variable. It is invariant under \(G\)-conjugation.

\begin{lemma}\label{lem:perfect}
The pairing \(b\) is nondegenerate. For one lift \(x_a\) of each
\(a\in A\), with \(x_0=1\), the matrices \(T_a=x_a\) form a basis of
\(\End(V)\). Under conjugation by \(N\), the line \(\C T_a\) has
character \(a'\mapsto b(a',a)\). Moreover
\(\tr(T_a)=0\) for \(a\ne0\).
\end{lemma}
\begin{proof}
If \(b(a',a)=1\) for all \(a'\), the matrix \(T_a\) commutes with
\(N\). Lemma~\ref{lem:restriction} and Schur's lemma make it scalar;
the definition of \(Z\) then gives \(a=0\). This proves nondegeneracy.
The conjugation assertion follows directly from \eqref{eq:b}.
Nondegeneracy makes these \(|A|=n^2\) characters distinct. Their
nonzero eigenvectors \(T_a\) are consequently linearly independent,
and their number is \(\dim\End(V)\). For \(a\ne0\), choose \(a'\) with
\(b(a',a)\ne1\). Taking traces in
\(T_{a'}T_aT_{a'}^{-1}=b(a',a)T_a\) proves the last assertion.
\end{proof}

\begin{proposition}\label{prop:permutation}
As representations of \(Q\),
\begin{equation}\label{eq:permutation}
 V\otimes V^\vee\simeq\C[Q/C]=\Ind_C^Q\mathbf1.
\end{equation}
Consequently, with every finite local factor included,
\begin{equation}\label{eq:zeta}
 L_F(s,\rho\otimes\rho^\vee)=\zeta_M(s).
\end{equation}
If \(g\in G\) maps to \(Q\setminus A\), then
\begin{equation}\label{eq:trace-one}
 |\tr\rho(g)|^2=1,\qquad \rho(g)^3\text{ is scalar}.
\end{equation}
Here \(\rho(g)\) denotes the matrix of the already faithful
\(G\)-representation.
\end{proposition}
\begin{proof}
The scalar subgroup acts trivially on \(\End(V)\), so the action
factors through \(Q\). Lemma~\ref{lem:perfect} says that its
restriction to \(A\) contains every character of \(A\) once.
The zero character has line \(\C I\), on which all of \(Q\) acts
trivially. The action of \(C\) on nontrivial characters is free:
if a character \(\chi\) is fixed by \(c\), then
\(\chi((c-1)a)=1\) for every \(a\); the map \(c-1\) is bijective by
\eqref{eq:free}, so \(\chi=1\).

For each orbit of three nontrivial characters, its three weight lines
form the irreducible representation \(\Ind_A^Q\chi\).
Indeed the induced representation has exactly those three distinct
\(A\)-weights and is irreducible by the usual inner-product form of
Frobenius reciprocity. A nonzero map into the three weight lines is
therefore an isomorphism. The affine action of \(Q=A\rtimes C\) on
\(A\simeq Q/C\) has precisely the same decomposition after Fourier
transform on \(A\). This proves \eqref{eq:permutation}.
Artin induction, including its ramified factors, gives
\eqref{eq:zeta}.

An affine transformation \(a'\mapsto a+c^j(a')\), \(j=1,2\), has a
unique fixed point because \(1-c^j\) is bijective. Its permutation
character is therefore one. Since the action on \(V\) is unitary, the
character of \(V\otimes V^\vee\) is \(|\tr\rho(g)|^2\). Finally
\((1+c+c^2)=0\) on \(A\): multiply by the bijection \(c-1\) and use
\(c^3-1=0\). Thus every element of \(Q\setminus A\) has order three,
which proves the scalar assertion.
\end{proof}

\section{A specified cyclic descent}\label{sec:descent}

We first make explicit the finite-group induction used to obtain the
automorphic representation over \(E\). Choose a maximal isotropic
subgroup \(L\subset A\) for \(b\), and let \(H\) be its inverse image
in \(N\). If \(a\in L^\perp\), then \(\langle L,a\rangle\) is again
isotropic, since \(b\) is alternating. Maximality gives
\(L=L^\perp\). For a perfect pairing on a finite abelian group,
\(|L|\,|L^\perp|=|A|\): restriction of characters onto \(L\) is
surjective, with annihilator \(L^\perp\).
It follows that \(|L|=n\).

The group \(H\) is abelian because its commutators are the trivial
scalars \(b(L,L)\). It is normal in \(N\), since \(N/Z=A\) is abelian.
Choose a one-dimensional constituent \(\theta\) of \(V|_H\).
On \(Z\), it equals the faithful scalar character of \(V\).
An element \(x_a\in N\) stabilizes \(\theta\) precisely when
\(b(a,L)=1\), equivalently \(a\in L^\perp=L\).
Thus the inertia group of \(\theta\) in \(N\) is exactly \(H\).
Clifford theory (or Frobenius reciprocity and the distinct conjugate
characters on \(H\)) gives
\begin{equation}\label{eq:induction}
 V|_N\simeq\Ind_H^N\theta.
\end{equation}
The induced module is irreducible, has dimension \([N:H]=n\), and
contains \(V|_N\), which also verifies the isomorphism directly.

The quotient \(N/H\) is finite abelian. Choose a chain
\begin{equation}\label{eq:chain}
 H=H_0\triangleleft H_1\triangleleft\cdots\triangleleft H_r=N
\end{equation}
with each quotient \(H_i/H_{i-1}\) cyclic of prime order.
Every \(\Ind_H^{H_i}\theta\) is irreducible: otherwise its induction
to \(N\), equal to \eqref{eq:induction}, would decompose. Let
\(\widetilde K/F\) be the extension cut out by \(\rho\), with group
\(G\). Since \(\widetilde K^N=E\), the fixed fields in
\eqref{eq:chain} form a tower of cyclic prime-degree extensions
ending at \(E\).

We use the following classical automorphic results
\cite{AC,JS,JPSS} in their stated forms.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item Class field theory associates a finite-order Hecke character
to a finite one-dimensional Galois character. Cyclic automorphic
induction and base change exist for cyclic prime-degree extensions
and match unramified induction and restriction of parameters.
Induction of a cuspidal representation is cuspidal if its distinct
Galois conjugates are inequivalent.
\item A Galois-invariant cuspidal representation over a cyclic
prime-degree extension descends to a cuspidal representation. Its
cuspidal descents form a single orbit under twisting by the characters
of that extension. Base change carries central characters by norm.
\item Cuspidal representations of \(\GL_n\) satisfying equality of
their unramified local components outside a finite set are isomorphic
(strong multiplicity one).
\end{enumerate}
These are the deep automorphic inputs; no new descent theorem is
assumed. Their use for the present family is also described explicitly
in \cite[Proposition 1 and \S5]{Lapid}.

Start with the Hecke character corresponding to \(\theta\) over
\(\widetilde K^H\) and apply cyclic automorphic induction along
\eqref{eq:chain}. The representation at every stage is cuspidal.
To check this last point, if two conjugates of an intermediate
cuspidal representation were isomorphic, unramified matching and
Chebotarev would identify the corresponding finite Galois
representations. Induction to the next group in \eqref{eq:chain}
would then be reducible, contradicting the preceding paragraph.
We obtain a cuspidal representation \(\Pi_E\) matching
\(\rho|_{G_E}\) outside a finite set. The finite-order initial
character is unitary, and cyclic induction preserves unitarity.

Conjugation by \(\Gal(E/F)\) fixes the Galois representation
\(\rho|_{G_E}\). Matching and strong multiplicity one consequently
show that \(\Pi_E\) is invariant. By cyclic descent it has a
cuspidal descent \(\pi_0\) over \(F\). We take this descent unitary;
equivalently, its nonunitary real norm twist would remain nonunitary
after base change, contrary to the unitarity of \(\Pi_E\).

Let \(\eta\) be a generator of the order-three group of Hecke
characters associated with \(E/F\). The central characters of
\(\Pi_E\) and \(\rho|_{G_E}\) are equal by their unramified matching
and class field theory. Hence
\(\omega_{\pi_0}/\det\rho=\eta^a\) for some integer \(a\) modulo
three. Twisting \(\pi_0\) by \(\eta^j\) changes this ratio to
\(\eta^{a+jn}\). By \eqref{eq:coprime} there is exactly one choice
of \(j\) modulo three giving ratio one. Denote the resulting descent
by \(\pi\). The cyclic descent fiber statement proves its uniqueness
with the asserted central character. No matching of \(\pi\) with
\(\rho\) at inert primes has been assumed.

\section{The cubic spectral calculation}\label{sec:spectral}

Fix \(\omega=e^{2\pi i/3}\). For a multiset \(Y\) of complex numbers
write \(p_m(Y)=\sum_{y\in Y}y^m\), and put
\(L_x(Y)=\prod_{y\in Y}(1-yx)^{-1}\). Superscripts in a multiset
below denote multiplicities, not powers.

\begin{lemma}\label{lem:spectral}
Let \(n\ge1\) with \(3\nmid n\), and write
\(n=3k+\epsilon\), \(\epsilon\in\{1,-1\}\). Put
\[
 X=\{1^{[k+\epsilon]},\omega^{[k]},(\omega^2)^{[k]}\}.
\]
Let \(Y\) be a multiset of \(n\) cube roots of unity with product one.
Set \(D=|p_1(Y)|^2\) and \(\delta=D-1\). Then
\begin{equation}\label{eq:delta}
 \delta\in3\Z_{\ge0},\qquad \delta=0\ \Longleftrightarrow\ Y=X.
\end{equation}
Moreover
\begin{equation}\label{eq:local-positive}
 \frac{L_x(Y\otimes Y^\vee)}{L_x(X\otimes X^\vee)}
 =\left(\frac{1+x+x^2}{(1-x)^2}\right)^{\delta/3},
\end{equation}
as an identity of rational functions and of formal power series at
zero. Here \(Y\otimes Y^\vee\) is the multiset of all ratios
\(y/y'\).
\end{lemma}
\begin{proof}
Let \((n_0,n_1,n_2)\) be the multiplicities of \(1,\omega,\omega^2\)
in \(Y\), and set \(a=n_0-n_2\), \(b=n_1-n_2\). Since
\(1+\omega+\omega^2=0\),
\begin{equation}\label{eq:norm}
 p_1(Y)=a+b\omega,\qquad
 D=a^2-ab+b^2
   =\left(a-\frac b2\right)^2+\frac{3b^2}{4}.
\end{equation}
We have \(a+b=n-3n_2\), and hence
\(D\equiv(a+b)^2\equiv n^2\equiv1\pmod3\).
The nonnegative integer \(D\) is thus at least one, giving the first
part of \eqref{eq:delta}. The determinant condition is
\(n_1+2n_2\equiv0\pmod3\), or \(b\equiv0\pmod3\).

If \(D=1\), the last expression in \eqref{eq:norm} implies
\(|b|\le1\). Therefore \(b=0\), and \(a=1\) or \(-1\).
The congruence \(a+b\equiv n\pmod3\) selects \(a=\epsilon\).
Solving gives \(n_1=n_2=k\) and \(n_0=k+\epsilon\).
Conversely these values have determinant one and \(D=1\).

If \(3\mid m\), then \(|p_m(Y)|^2=n^2=|p_m(X)|^2\).
If \(3\nmid m\), conjugation interchanges the two possible traces,
so \(|p_m(Y)|^2=D\) and \(|p_m(X)|^2=1\).
The formal logarithm of the left side of \eqref{eq:local-positive}
is consequently
\begin{align*}
 \sum_{m\ge1}\frac{|p_m(Y)|^2-|p_m(X)|^2}{m}x^m
 &=\delta\sum_{3\nmid m}\frac{x^m}{m}\\
 &=\delta\left(-\log(1-x)+\frac13\log(1-x^3)\right).
\end{align*}
Exponentiating proves \eqref{eq:local-positive}, because
\((1-x^3)/(1-x)^3=(1+x+x^2)/(1-x)^2\).
\end{proof}

The basic factor in this identity has the particularly simple
expansion
\begin{equation}\label{eq:F}
 f(x):=\frac{1+x+x^2}{(1-x)^2}
     =1+\sum_{r\ge1}3r x^r.
\end{equation}
Indeed \((1-x)^{-2}=\sum_{r\ge0}(r+1)x^r\); the coefficient is
three for \(r=1\), and \((r+1)+r+(r-1)=3r\) for \(r\ge2\).
Thus every factor in \eqref{eq:local-positive} has nonnegative
integer coefficients. Its coefficient of \(x\) is \(\delta\), and
it is identically one exactly when the spectra agree.

\section{The global positive quotient}\label{sec:quotient}

Choose a finite set \(S\) of finite places of \(F\) containing all
places ramified in \(\widetilde K/F\), all places where \(\pi\) is
ramified, and all places below the finite exceptional set in the
matching of \(\Pi_E\) with \(\rho|_{G_E}\).
For a function over \(F\), superscript \(S\) means omission of its
local factors at \(v\in S\). Define
\[
 \zeta_M^S(s)=\prod_{v\notin S}\prod_{w\mid v}
                (1-(\Nm w)^{-s})^{-1};
\]
thus on the right the places are those of \(M\) above \(v\).

For \(v\notin S\) split in \(E/F\), base change gives equality of
the parameters of \(\pi_v\) and \(\rho(\operatorname{Frob}_v)\).
Now suppose that \(v\) is inert in \(E/F\), and put
\(g=\rho(\operatorname{Frob}_v)\). Proposition~\ref{prop:permutation}
gives \(g^3=uI\) and \(|\tr g|^2=1\). If \(d=\det g\), then
\(d^3=u^n\). There is a unique \(t\in\C^\times\) with
\begin{equation}\label{eq:t}
 t^3=u,\qquad t^n=d.
\end{equation}
To see this, choose one cube root of \(u\). The ratio of its \(n\)-th
power to \(d\) is a cube root of unity; multiplication of the chosen
root by a cube root of unity changes that ratio bijectively, since
\(3\nmid n\). All the numbers here are roots of unity, so \(|t|=1\).

Unramified cyclic base change cubes the Satake eigenvalues at an
inert place. Since \(\Pi_E\) matches \(\rho|_{G_E}\), every
eigenvalue \(\alpha\) of \(\pi_v\) satisfies \(\alpha^3=u\).
Their product is \(d\), by the central-character normalization.
Divide both the spectrum of \(g\) and that of \(\pi_v\) by \(t\).
Both resulting multisets consist of cube roots of unity and have
product one. The first has squared trace norm one; it is exactly
\(X\) in Lemma~\ref{lem:spectral}. Denote the second by \(Y_v\), and
write
\(\delta_v=|p_1(Y_v)|^2-1\).
For split places set \(\delta_v=0\). We have proved
\begin{equation}\label{eq:bad}
 0\le\delta_v\le n^2-1,\quad \delta_v\in3\Z,
 \qquad v\in\mathcal B\ \Longleftrightarrow\ \delta_v>0.
\end{equation}
In particular all unramified parameters of \(\pi\) outside \(S\)
have modulus one; no general Ramanujan conjecture is being used.

The unramified Rankin--Selberg factor has eigenvalues all pairwise
ratios of Satake eigenvalues. The scalar \(t\) cancels in these
ratios. Lemma~\ref{lem:spectral} and \eqref{eq:zeta} therefore give,
initially for \(\Rea s>1\),
\begin{equation}\label{eq:R}
 R(s):=\frac{L_F^S(s,\pi\times\pi^\vee)}{\zeta_M^S(s)}
     =\prod_{v\notin S} f((\Nm v)^{-s})^{\delta_v/3}.
\end{equation}
This Euler product converges absolutely in that half-plane, since
the exponents are bounded and the first nonconstant term of each
factor is \(O((\Nm v)^{-s})\).

Expanding the product gives an ordinary Dirichlet series
\begin{equation}\label{eq:DS}
 R(s)=\sum_{m\ge1}a_m m^{-s},\qquad a_m\ge0.
\end{equation}
One first expands over ideals of \(F\), and then sums the
nonnegative coefficients of ideals with the same positive integer
norm. There are finitely many ideals of bounded norm, so every
\(a_m\) is well defined. Equality of norms at different prime ideals
causes no cancellation or sign change.

We recall exactly the analytic input used here. For a unitary
cuspidal representation \(\pi\) of \(\GL_n\), its self
Rankin--Selberg function has meromorphic continuation, its incomplete
function at any fixed finite set has a simple pole with nonzero
residue at \(s=1\), and it has no pole at a real point
\(0<s<1\). These are the classical Rankin--Selberg pole and
continuation theorems \cite{JS,JPSS}. The Dedekind function has a
simple pole with nonzero residue at one and meromorphic continuation
to \(\C\). Consequently \(R\) is meromorphic on \(\C\), and is
holomorphic and nonzero at one. The omitted factors in
\(\zeta_M^S\) have zeros only on \(\Rea s=0\); thus
\eqref{eq:nonvanishing}, when assumed, makes \(R\) holomorphic at
every positive real point.

Already without \eqref{eq:nonvanishing}, positivity gives
\begin{equation}\label{eq:logbound}
 \log R(\sigma)
 =\sum_{v\notin S}\delta_v
      \sum_{3\nmid r}\frac{(\Nm v)^{-r\sigma}}r
 \ \ge\sum_{v\notin S}\delta_v(\Nm v)^{-\sigma}
 \qquad(\sigma>1).
\end{equation}
The left side has a finite limit as \(\sigma\downarrow1\), because
\(R(1)\) is positive and nonzero. Monotone convergence and
\eqref{eq:bad} imply
\(\sum_v\delta_v/(\Nm v)<\infty\), proving
\eqref{eq:summability}. Its Dirichlet density is zero because
\[
 0\le
 \frac{\sum_{v\in\mathcal B}(\Nm v)^{-\sigma}}
      {\log(1/(\sigma-1))}
 \longrightarrow0\qquad(\sigma\downarrow1).
\]
This argument asserts Dirichlet density, and does not require an
assertion about natural relative prime density.

\section{Real nonvanishing and the endpoint at zero}\label{sec:Landau}

We include the needed positive-coefficient theorem in order to
specify the continuation-to-convergence step.

\begin{lemma}[Landau]\label{lem:Landau}
Let \(D(s)=\sum_{m\ge1}a_m m^{-s}\), with \(a_m\ge0\), have finite
abscissa of convergence \(\gamma\). Then its analytic function on
\(\Rea s>\gamma\) has a singularity at the real point \(\gamma\).
\end{lemma}
\begin{proof}
Suppose instead that it extends holomorphically to a disk centered
at \(\gamma\) of radius \(r>0\). Its continuation together with
the right half-plane is holomorphic on their union. Choose
\(0<\varepsilon<r/4\) and \(s_0=\gamma+\varepsilon\).
The disk centered at \(s_0\) with radius \(2\varepsilon\) lies in
this union: any of its points to the left of the line
\(\Rea s=\gamma\) lies within \(3\varepsilon<r\) of \(\gamma\).
The Taylor series at \(s_0\) therefore converges at
\(s_0-t\) for \(t=3\varepsilon/2\).

Termwise differentiation in the half-plane of convergence gives
\[
 (-1)^jD^{(j)}(s_0)
 =\sum_{m\ge1}a_m(\log m)^j m^{-s_0}\ge0.
\]
For each fixed \(j\), convergence of this derivative series follows
by comparing with the convergent series at any real point strictly
between \(\gamma\) and \(s_0\). Tonelli's theorem for the
nonnegative Taylor terms now yields
\begin{align*}
 D(s_0-t)
 &=\sum_{j\ge0}\frac{t^j}{j!}
      \sum_{m\ge1}a_m(\log m)^j m^{-s_0}\\
 &=\sum_{m\ge1}a_m m^{-s_0}
      \sum_{j\ge0}\frac{(t\log m)^j}{j!}
  =\sum_{m\ge1}a_m m^{-(s_0-t)}<\infty.
\end{align*}
But \(s_0-t=\gamma-\varepsilon/2<\gamma\), a contradiction.
This is the usual positive-coefficient argument
\cite[Theorem 10]{HR}.
\end{proof}

Assume now \eqref{eq:nonvanishing}. The abscissa of convergence of
\eqref{eq:DS} is at most one. If it were a positive real number,
Lemma~\ref{lem:Landau} would give a positive real singularity of
\(R\), contrary to Section~\ref{sec:quotient}. It follows that the
series converges at every real \(\sigma>0\), also when its abscissa
is \(-\infty\).

To be explicit about the use of the product after this continuation,
its finite Euler subproducts have nonnegative coefficients bounded
coefficientwise by those of \eqref{eq:DS}. Their values at
\(\sigma>0\) are therefore bounded by the sum of that convergent
series. Letting the finite sets of places increase recovers every
coefficient and proves convergence of the Euler product to the same
sum. Analytic uniqueness identifies this sum with the meromorphic
function \(R\) in \eqref{eq:R} wherever it is evaluated on the
positive real axis.

If \(\mathcal B\) were infinite, choose any finite subset
\(B_0\subset\mathcal B\). For \(\sigma>0\),
\begin{equation}\label{eq:lower}
 R(\sigma)\ge\prod_{v\in B_0}
          f((\Nm v)^{-\sigma})^{\delta_v/3}.
\end{equation}
As \(\sigma\downarrow0\), the expansion
\(1-e^{-\sigma\log\Nm v}\sim\sigma\log\Nm v\) gives
\begin{equation}\label{eq:zero-growth}
 f((\Nm v)^{-\sigma})
 \sim\frac3{\sigma^2(\log\Nm v)^2}.
\end{equation}
The right side of \eqref{eq:lower} is consequently asymptotic to
\(C_{B_0}\sigma^{-h_{B_0}}\), where
\[
 C_{B_0}=\prod_{v\in B_0}
       \left(\frac3{(\log\Nm v)^2}\right)^{\delta_v/3}>0,
 \qquad h_{B_0}=\frac23\sum_{v\in B_0}\delta_v\ge2|B_0|.
\]
On the other hand, meromorphy of \(R\) at zero supplies a fixed
integer \(h\ge0\) and a constant \(C\) such that
\(|R(\sigma)|\le C\sigma^{-h}\) for all sufficiently small positive
\(\sigma\). Choosing \(|B_0|>h/2\) contradicts the lower bound.
Thus \(\mathcal B\) is finite. This uses the finite order of a
meromorphic singularity at zero; Landau's theorem alone would not
give the conclusion.

\section{From cofinite matching to the full function}\label{sec:full}

The following general lemma accounts for finite places and infinity
without presupposing their local matching.

\begin{lemma}\label{lem:full}
Let \(\tau:G_F\to\GL_m(\C)\) have finite image, and let \(\Pi\) be
a cuspidal representation of \(\GL_m(\A_F)\), with \(m\ge2\).
If their unramified Euler factors agree outside a finite set of
places, then both the completed Artin function and \(L_F(s,\tau)\)
are entire.
\end{lemma}
\begin{proof}
Write
\[
 \Lambda(s,\tau)=C_\tau^{s/2}L_\infty(s,\tau)L_F(s,\tau),
 \qquad
 \Lambda(s,\Pi)=C_\Pi^{s/2}L_\infty(s,\Pi)L_F(s,\Pi),
\]
where the positive constants include the usual conductor and
discriminant contributions. Brauer's theorem and the classical
Artin functional equation \cite{Brauer} give meromorphic continuation of the
first function. The standard \(\GL_m\) theory gives the same
continuation and the functional equation for the second, which is
entire because \(\Pi\) is cuspidal and \(m\ge2\)
\cite{GJ}. Choose a finite set \(T\) containing every unmatched or
ramified finite place. In an initial right half-plane,
\begin{equation}\label{eq:Qratio}
 U(s):=\frac{\Lambda(s,\tau)}{\Lambda(s,\Pi)}
 =\left(\frac{C_\tau}{C_\Pi}\right)^{s/2}
   \frac{L_\infty(s,\tau)}{L_\infty(s,\Pi)}
   \prod_{v\in T}\frac{L_v(s,\tau)}{L_v(s,\Pi)}.
\end{equation}
For each finite place, write
\(L_v(s,\tau)=P_{\tau,v}((\Nm v)^{-s})^{-1}\) and
\(L_v(s,\Pi)=P_{\Pi,v}((\Nm v)^{-s})^{-1}\), with both
polynomials having constant term one. The eigenvalues of Frobenius
on the inertia invariants of \(\tau\) are roots of unity. Hence all
zeros of \(P_{\tau,v}\) have modulus one, and
\[
 \frac{L_v(s,\tau)}{L_v(s,\Pi)}
 =\frac{P_{\Pi,v}((\Nm v)^{-s})}
        {P_{\tau,v}((\Nm v)^{-s})}
\]
is holomorphic on \(\Rea s>0\). No bound on the roots of
\(P_{\Pi,v}\) is needed.

Put
\(\Gamma_{\mathbb R}(s)=\pi^{-s/2}\Gamma(s/2)\) and
\(\Gamma_{\mathbb C}(s)=2(2\pi)^{-s}\Gamma(s)\).
At a real place, the finite-image Artin parameter has gamma factor
\(\Gamma_{\mathbb R}(s)^a\Gamma_{\mathbb R}(s+1)^b\);
at a complex place it has \(\Gamma_{\mathbb C}(s)^m\).
These factors have no poles in \(\Rea s>0\). Every reciprocal
automorphic gamma factor is entire, being the reciprocal of a
product of shifted gamma functions times nonvanishing exponentials.
It follows that the right side of \eqref{eq:Qratio} is holomorphic
on \(\Rea s>0\). By meromorphic uniqueness it equals \(U\) there.

The same argument applies to the contragredients, since unramified
matching passes to them. With
\(U^\vee(s)=\Lambda(s,\tau^\vee)/\Lambda(s,\Pi^\vee)\), the two
completed functional equations give
\begin{equation}\label{eq:FEU}
 U(s)=\frac{\varepsilon(\tau)}{\varepsilon(\Pi)}
             U^\vee(1-s).
\end{equation}
Conductor powers have already been included in \(\Lambda\), so the
ratio here is constant and nonzero. The right side is holomorphic
on \(\Rea s<1\). This half-plane and \(\Rea s>0\) cover \(\C\).
Thus \(U\) is entire. Multiplying by the entire
\(\Lambda(s,\Pi)\) proves entire continuation of
\(\Lambda(s,\tau)\). Finally
\(C_\tau^{-s/2}/L_\infty(s,\tau)\) is entire, so the uncompleted
Artin function is entire as well.
\end{proof}

Section~\ref{sec:Landau} supplies the hypothesis of
Lemma~\ref{lem:full} for \((\tau,\Pi)=(\rho,\pi)\).
Together with Section~\ref{sec:quotient}, this completes the proof
of Theorem~\ref{thm:main}.

\section{A classical consequence for primitive solvable adjoints}
\label{sec:adjoint}

There is another unconditional statement whose scope must be kept
distinct from Theorem~\ref{thm:main}. A finite-group representation
is \emph{primitive} if it is irreducible and is not induced from a
representation of a proper subgroup, equivalently if it has no
nontrivial system of imprimitivity. Its adjoint here means
\(\Ad(V)=\End_0(V)\), the trace-zero endomorphisms.

\begin{proposition}\label{prop:adjoint}
Let \(\tau:G_F\to\GL(V)\) be primitive, irreducible, and have finite
solvable image \(G\). There exist subgroups \(J_i\subset G\) and
nontrivial one-dimensional characters \(\chi_i\) of \(J_i\) such that
\begin{equation}\label{eq:adjointind}
 \Ad(V)\simeq\bigoplus_i\Ind_{J_i}^G\chi_i.
\end{equation}
In particular the full Artin function \(L_F(s,\Ad\tau)\) is entire.
There is no parity restriction on \(\dim V\).
\end{proposition}

We use one classical structural theorem, in precisely this form:
a primitive irreducible representation of a finite solvable group
is, after inflation to a finite central extension, a tensor product
of strongly irreducible representations
\cite[Proposition 3.4]{Wilde}. Here ``strongly irreducible'' means
that restriction to each normal subgroup is either scalar or
irreducible. The theorem is a finite-group statement; it requires
no realization of the central extension as a Galois group.
To check its usual quasiprimitivity hypothesis, Clifford theory
shows that a nonhomogeneous restriction to a normal subgroup would
induce the representation from a proper inertia subgroup, contrary
to primitivity. Thus every such restriction is homogeneous.
A finite central extension of a solvable group remains solvable,
so the solvability needed for the factors is preserved as well.

\begin{proof}[Proof of Proposition~\ref{prop:adjoint}]
First let a finite solvable group \(B\) act faithfully and strongly
irreducibly on \(W\), with \(d=\dim W>1\). Set \(Z_B=Z(B)\).
By faithfulness and Schur's lemma, \(Z_B\) consists exactly of the
scalar elements. Choose \(D\triangleleft B\) with
\(D/Z_B\) a minimal nontrivial normal subgroup of \(B/Z_B\).
Solvability makes \(D/Z_B\) elementary abelian. The restriction
of \(W\) to \(D\) is not scalar, since \(D\not\subset Z_B\), so
strong irreducibility makes it irreducible. Any element of \(Z(D)\)
then acts as a scalar on \(W\), giving \(Z(D)=Z_B\).

The faithful scalar character \(\lambda\) of \(Z_B\) defines the
alternating pairing
\[
 (xZ_B,yZ_B)\longmapsto\lambda([x,y])
     \quad\text{on }D/Z_B.
\]
It is nondegenerate: an element in its radical commutes with all
of \(D\), because \(\lambda\) is faithful, and hence lies in
\(Z(D)=Z_B\). As in Lemma~\ref{lem:perfect}, the character
\(\vartheta\) of \(W|_D\) vanishes outside \(Z_B\). Character
orthogonality therefore gives
\[
 1=\frac1{|D|}\sum_{x\in D}|\vartheta(x)|^2
   =\frac{|Z_B|d^2}{|D|},\qquad |D:Z_B|=d^2.
\]
The matrices of one representative from each coset in \(D/Z_B\)
thus give \(d^2\) distinct conjugation weight lines and a basis of
\(\End(W)\). Normality of \(D\) makes \(B\) permute these lines,
possibly with scalar multipliers. One line is \(\C I\); every
other basis matrix has trace zero.

Now apply the quoted structural theorem to \(V\). It supplies a
finite central extension \(p:\widetilde G\to G\) and strongly
irreducible modules \(W_1,\ldots,W_r\) with
\(p^*V\simeq W_1\otimes\cdots\otimes W_r\).
For each nonlinear factor apply the preceding argument to its
faithful image; a linear factor contributes only its identity
endomorphism. The tensor products of the resulting basis matrices
give a basis of
\(\End(V)\simeq\bigotimes_i\End(W_i)\) whose lines are permuted
by \(\widetilde G\). The identity tensor is \(I_V\). Every other
tensor has a factor of trace zero and consequently has trace zero.
Since \(\ker p\) is central, it acts by scalars on every \(W_i\),
and trivially on \(\End(W_i)\). The line action therefore descends
to \(G\).

For each \(G\)-orbit of nonidentity lines, choose one line, let
\(J_i\) be its stabilizer, and let \(\chi_i\) be its scalar action.
The orbit span is \(\Ind_{J_i}^G\chi_i\): the induced-module map
sends a coset translate of a chosen nonzero line vector to its
translate in \(\End(V)\). Distinct cosets give distinct independent
basis lines, proving bijectivity. If \(\chi_i\) were trivial,
Frobenius reciprocity would give a \(G\)-fixed vector in this
trace-zero orbit span. But
\(\End_G(V)=\C I_V\), and a nonzero scalar matrix in characteristic
zero does not have trace zero. Thus every \(\chi_i\) is nontrivial,
which proves \eqref{eq:adjointind}.

Let \(L/F\) be the extension cut out by \(\tau\), and put
\(F_i=L^{J_i}\). Full Artin induction gives
\[
 L_F(s,\Ad\tau)=\prod_i L_{F_i}(s,\chi_i).
\]
Each factor is the entire Hecke \(L\)-function of a nontrivial
finite-order character. This proves the assertion. In degree one
the adjoint is zero and the empty product is one.
\end{proof}

This proposition is a consequence of classical structure theory,
not a proof of the original Artin conjecture for all primitive
solvable representations. Nor does the proof claim that every
irreducible constituent of the adjoint is itself monomial: the
positive induced decomposition \eqref{eq:adjointind} is the precise
statement needed. Wilde's stronger permutation-character conclusion
for \(V\otimes V^\vee\) has an odd-degree hypothesis
\cite[Theorem C and the subsequent even-degree discussion]{Wilde};
the monomial line argument above does not.

\section{Scope of the criterion}\label{sec:scope}

For the finite-field family, a useful order-three transformation is
\[
 c=\begin{pmatrix}0&-1\\1&-1\end{pmatrix}\in\operatorname{SL}_2(\F_q),
 \qquad c^3=I,\quad\det(c-I)=3.
\]
When \(3\nmid q\), this action is fixed-point-free on nonzero
vectors of \(\F_q^2\). Given an irreducible degree-\(q\)
representation with this projective image, Theorem~\ref{thm:main}
applies with \([M:F]=q^2\). This is a recognizable classical
family with unbounded possible degree, not a condition formulated
in terms of an unknown local matching set.

The case \(q=2\) is tetrahedral and its automorphy is classical
\cite{Langlands,Tunnell}. Some other instances are already monomial
and hence have holomorphic Artin functions by Hecke theory. For
example, in the finite-field Heisenberg setting where the
commutator pairing comes from the standard alternating form,
\(q\equiv1\pmod3\) gives a \(C\)-invariant isotropic
\(\F_q\)-line. More generally, whenever \(A\) has a
\(C\)-invariant maximal isotropic subgroup \(L\), let \(H\) be its
preimage as in Section~\ref{sec:descent}, and let \(J\) be the
preimage of \(L\rtimes C\) in \(G\). The characters of \(H\)
extending the scalar character form a set of size \(|H/Z|=n\),
permuted by \(J/H=C_3\). Since \(3\nmid n\), it has a fixed
character \(\theta\). The cyclic-extension argument of
Lemma~\ref{lem:restriction} extends \(\theta\) to \(J\).
Nondegeneracy of \(b\) makes \(N/H\) act freely and transitively
on these \(n\) characters. Thus this \(\theta\) is conjugate to
the character chosen in Section~\ref{sec:descent}, and
\(\Ind_H^N\theta\simeq V|_N\).
The induction to \(G\) of the chosen extension of \(\theta\) to
\(J\) restricts irreducibly to \(N\), namely as
\(\Ind_H^N\theta\), and is therefore irreducible. Its difference
from \(\rho\) is a character of \(G/N\), so \(\rho\) too is
induced from a linear character of \(J\). This proves the stated
monomiality. Such an inducing subgroup need not be subnormal;
this observation about Hecke holomorphy is not by itself a general
automorphic induction theorem.

The nonsplit finite-field action \(q\equiv2\pmod3\), \(q>2\), is
therefore a natural place to apply the conditional criterion.
In characteristic two one must specify an actual finite-image
representation with the stated projective image. The elementary
upper-unitriangular Heisenberg model does not automatically supply
every required order-three action. Our projective hypotheses avoid
any implicit use of such a construction.

The generalized Riemann hypothesis for \(\zeta_M\), together with
\(\zeta_M(1/2)\ne0\), is a sufficient condition for
\eqref{eq:nonvanishing}. The generalized Riemann hypothesis alone
does not exclude a zero at the central point. Finally, neither
Theorem~\ref{thm:main} nor Proposition~\ref{prop:adjoint} is a
three-dimensional solvable Artin theorem: the former has
\(3\nmid n\), and the latter concerns the adjoint function.

\clearpage
\appendix
\section{Complete finite computation}\label{app:certificate}
\lstset{basicstyle=\ttfamily\fontsize{8.2}{9.5}\selectfont}

Lemma~\ref{lem:spectral} was proved for every degree by
\eqref{eq:norm} and its congruences. The following independent
finite check enumerates every nonnegative multiplicity triple of
sum \(n\le1000\), excluding multiples of three. It checks the
positivity congruence for all triples and the precise equality
case for every determinant-one triple. Python's integers have
arbitrary precision. No external data or third-party package is
used. Run the displayed source with Python 3 without the
\texttt{-O} option, so that assertions are active.

\begin{lstlisting}[language=Python]
"""Exhaustive exact-integer check of the cubic spectral lemma.

Run with Python 3 (without -O). No third-party packages or data are used.
This finite check is not a substitute for the proof for all degrees.
"""
import json

LIMIT = 1000
triples = determinant_one = equality_cases = 0
for n in range(1, LIMIT + 1):
    if n % 3 == 0:
        continue
    epsilon = 1 if n % 3 == 1 else -1
    k = (n - epsilon) // 3
    target = (k + epsilon, k, k)
    equalities_in_degree = 0
    for n2 in range(n + 1):
        for n1 in range(n - n2 + 1):
            n0 = n - n1 - n2
            a, b = n0 - n2, n1 - n2
            D = a * a - a * b + b * b
            triples += 1
            assert D >= 1 and (D - 1) % 3 == 0
            if (n1 + 2 * n2) % 3 != 0:
                continue
            determinant_one += 1
            assert (D == 1) == ((n0, n1, n2) == target)
            if D == 1:
                equalities_in_degree += 1
                equality_cases += 1
    assert equalities_in_degree == 1

assert equality_cases == LIMIT - LIMIT // 3
print(json.dumps({
    "maximum_degree": LIMIT,
    "multiplicity_triples_checked": triples,
    "determinant_one_triples_checked": determinant_one,
    "norm_one_determinant_one_cases": equality_cases,
    "expected_one_per_degree": LIMIT - LIMIT // 3,
    "arithmetic": "Python arbitrary-precision integers",
    "status": "PASS"
}, indent=2))
\end{lstlisting}

\noindent\begin{minipage}{\linewidth}
The complete output of the run used for this manuscript is:
\begin{lstlisting}
{
  "maximum_degree": 1000,
  "multiplicity_triples_checked": 111779112,
  "determinant_one_triples_checked": 37259704,
  "norm_one_determinant_one_cases": 667,
  "expected_one_per_degree": 667,
  "arithmetic": "Python arbitrary-precision integers",
  "status": "PASS"
}
\end{lstlisting}
\end{minipage}\par\medskip
There are \(1000-\lfloor1000/3\rfloor=667\) eligible degrees and
exactly one determinant-one equality case in each. The computation
checks the finite normalization and equality cases only. It
certifies neither unbounded-degree statements nor global
holomorphy; those conclusions follow from the proofs in the text.

\end{document}